\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{update=false}{epstopdf}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.18in,includehead]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{url}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Sample order and exact counts in pallet loading},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\res}[2]{\langle #1\rangle_{#2}}
\newcommand{\opt}{\operatorname{Opt}}
\newcommand{\ind}[1]{[\,#1\,]}
\allowdisplaybreaks[2]
\title[Sample order in pallet loading]{Sample order and exact counts in pallet loading}
\author{Nazeeh Abdul-Hadi}
\subjclass[2020]{Primary 05B45, 68Q25. Secondary 52C15, 05C38}
\keywords{Pallet loading, orthogonal packing, succinct certificates, congruences}
\date{}
\begin{document}
\begin{abstract}
We determine when two classes of rectangular pallets can attain
a residue bound on waste. Both tile orientations are allowed.
Write the reduced tile lengths as \(a<b\) and a filling of
the height as \(\alpha a+\beta b\), with \(0\le\alpha<b\)
and \(1\le\beta<a\). In the first class \(2b<\alpha a<3b\)
and \(\beta\ge2\).
The second has \(3b<\alpha a<4b\) and one column residue
with an extra occurrence and a strictly smaller positive-sign
product. When the unrounded count is integral, rejection excludes
it at any width and acceptance realizes it at sufficient width.
These tests yield polynomial
bit-time optimization on long strips under explicit size
conditions. In particular both pallet dimensions and both
tile lengths may be exponential in the input length.
We give a family on which the aggregate movement counts balance
but their order precludes equality. For tiles of sides \(9\)
and \(9d+4\) we obtain a sharp example at every width in
an arithmetic progression, using at most six grids.
The unrestricted certificate question remains open.
\end{abstract}
\maketitle

\section{Counting tiles in binary}

Can \(n\) copies of a rectangle with sides \(u,v\) fit in
a rectangle with sides \(A,B\)? Problem~55 of the Open Problems
Project \cite{TOPP} allows real translations, independent quarter
turns, and contact along the boundaries. The five positive integers
are encoded in binary. A list of the tiles can be exponentially
long in the input length \(\mathcal L\). Membership of this
decision problem in \(\mathsf{NP}\) is open \cite{Marenco}.

Write \(\opt(W,H;a,b)\) for the optimum tile count and
\(\res{x}{r}\) for the least nonnegative residue of \(x\)
modulo \(r\). Divide by the greatest common divisor of the tile
lengths and floor the two pallet dimensions. Call the coprime
tile lengths \(a\le b\). One can floor both lower coordinates
of every scaled tile. Indeed each separation on one axis is
preserved because tile lengths are integral, and the same holds
at the walls. Conversely scale an integral packing back. Use
half-open cells indexed from zero.

Compact each wall to the largest nonnegative integer combination
of \(a,b\) at most its length. To see that this is exact, fix a
valid separating inequality for each pair of tiles in a packing.
On each axis direct the resulting edges from earlier tile to later
tile, with the length of the earlier tile on that axis as weight.
These graphs are acyclic. Set each lower coordinate to the maximum
weight of a path ending at that tile, including the empty path.
The inequalities still hold, no coordinate increased, and each
upper coordinate is a combination of the required form. The two
wall computations take polynomial bit time by fixed-dimensional
integer programming \cite{Lenstra}. Call the compacted walls \(W,H\),
in either order, and set
\begin{equation}\label{height}
 H=U+\beta b,\qquad U=\alpha a,\qquad
 0\le\alpha<b,\qquad \beta\ge0 .
\end{equation}
Reduce any representation to this one by replacing \(b\)
copies of \(a\) by \(a\) copies of \(b\). It is unique under
the displayed restrictions. If \(\beta<a\) there is no other
nonnegative representation at all.

\begin{theorem}\label{main}
Suppose \(4\le a<b,\ b\ge4a^3,\ W\ge800a^4b\) and
\(\beta<a\). The optimum can be computed in polynomial bit
time in either of the following cases.
\begin{enumerate}
\item \(2b<U<3b\).
\item \(3b<U<4b,\ \beta\ge1,\ \res Wb=1\) and
      \(1+\res Hb<b\).
\end{enumerate}
A certificate for an optimum uses \(O(\mathcal L)\) bits.
Verification and access to any one grid take polynomial bit
time without expanding the packing.
\end{theorem}

Here a grid is a full rectangular array of tiles of a single
orientation. Verifying a list of grids takes only their row and
column counts, orientations, coordinates, containment, mutual
separation and total count. Our certificates specify the lists
by arithmetic, even when there are exponentially many grids.
An optimum certificate proves feasibility for all smaller requests
by deletion.

The restriction in the first case concerns the portion \(U\) of
the height. For instance \(\beta\) can be close to \(a\).
Earlier work \cite{Four} treats the total height \(H<4b\)
on long strips. For many larger heights the methods of
\cite{Turns} give two consecutive candidates by polynomial-time
arithmetic, including a construction for the smaller count.
A further search for the last tile may use time exponential
in a polynomial in \(a\). The tests of \cite{Band} replace that
search for certain slopes and residue ranges. The present
work treats all residues in the first case and derives an order
condition in the second. The width-period reduction
\cite{Period} has a core bound depending on the numerical height.
Here we describe the packing on the full strip.

\begin{theorem}\label{six}
For integers \(d\ge3,\ j\ge0\), put
\[
 b=9d+4,\qquad H=8b+24,\qquad W=(5+9j)b+1 .
\]
Then
\[
                  \opt(W,H;9,b)=40d+31+jH .
\]
At most six grids suffice. No size conditions from
Theorem~\ref{main} are needed.
\end{theorem}

For example \(435\) by \(272\) admits exactly \(423\) tiles of
size \(9\) by \(31\). A \(424\)th would leave \(24\) empty unit
cells. The obstruction to that count will use the order of
the columns congruent to zero modulo \(31\). We first develop
the common sample argument, then prove Theorem~\ref{six}
before giving both general tests.

\section{What equality forces}

Take \(4\le a<b\le\min(W,H)\), coprime tile lengths, and
\eqref{height} with \(0<\alpha<b,\ 1\le\beta<a\). Write
\begin{equation}\label{board}
 W=Qb+sD,\quad U=mb+sF,\quad
 s\in\{-1,1\},\quad D,F>0,\quad D+F\le b,\quad m\ge1 .
\end{equation}
A horizontal tile has width \(b\), a vertical tile width \(a\).
A sample consists of all columns with one fixed residue modulo \(b\).
There are \(D\) special samples of size \(Q+s\). The other
\(b-D\) samples, of size \(Q\), are ordinary. Use the same
terminology on the other axis, with \(F\) special samples.
The bar bound for the modulus \(b\) is \(DF\)
\cite{Barnes}, possibly tied with \((b-D)(b-F)\).

For clarity, the vacancy count at a pair of residues \(i,j\)
is \(N_i M_j-u_i-v_j\). Here \(N_i,M_j\) are the two sample
sizes. A tile of height \(b\) contributes the same number at
column residue \(i\) for each row residue \(j\), and conversely
for width \(b\). In each of the four blocks given by the two
sample sizes on either axis, the minimum entry is obtained by
maximizing the two subtracted terms independently. Thus the
minima of the two blocks with both samples large or both small
sum to one more than the sum of the remaining minima.
At least one of the first two blocks has all entries positive.
If waste is \(DF\), for some minimizing sign the special by
special block consists entirely of ones and all other entries
vanish. In a tie, test both signs. We call this condition on
the vacancy table \emph{equality for the sign}.

The waste at any feasible count is \(DF+be\) with \(e\) a
nonnegative integer, since \(DF\equiv WH\bmod b\).
To test equality assume throughout that
\(WH-DF\equiv0\bmod ab\). Put
\begin{align}
 \ell&=\res{-sb}a,\quad F=m\ell+ja,\quad
 \rho=\res{-sW}a,\quad y=a-\rho,\notag\\
 c&=(\beta\rho-mD)/a,\qquad p=\beta-c . \label{charges}
\end{align}
Here \(j,c\) are integers, by \(a\mid U\) and
\((WH-DF)/b=\beta W+QU+smD\). In particular \(c<\beta\).

\begin{lemma}\label{walk}
Let \(B_x,V_x\) count horizontal and vertical tiles meeting
column \(x\). Under equality for the sign, put
\[
        t_x=H-aB_x-bV_x,\qquad f_x=s(V_x-\beta).
\]
On an ordinary sample \(B_x=\alpha,\ V_x=\beta\).
On each special sample, in order from left to right,
\[
 \sum f_x=m,\quad \sum t_x=F,\quad
 t_x\ge0,\quad t_x\equiv\ell f_x\bmod a .
\]
At any prefix of the sample, with sums \(Z,T\), one has
\begin{equation}\label{path}
             0\le Zb+sT\le U,\qquad 0\le Z\le m .
\end{equation}
For \(s=-1\) the level is in \([1,m-1]\) between the
first and last nonzero steps. Finally, sum \(f_x\) by residue
\(i=\res xa\) for \(s=-1\) and \(i=\res{-1-x}a\) for \(s=1\).
The result is \(p\) for \(i<\rho\), and \(-c\) otherwise.
\end{lemma}

\begin{proof}
This is the sample argument of \cite[Section 5]{Band}.
An ordinary column is full, so use uniqueness in \eqref{height}.
Each horizontal tile meets every sample once. Hence
\(\sum B_x=Q\alpha\) on every sample, including a special one.
The vacancy table gives \(\sum t_x=F\) on a special sample,
and the height equation gives the other assertions on totals
and congruences.

At \(x=ib+r\) of a special sample, the sum of \(B\) on the
sample through \(x\) counts horizontal tiles starting at or
before \(x\). Indeed the first point of that sample in each
horizontal tile occurs within \(b-1\) units of its left end,
and the next sample point is \(x+b\). This sum lies between
\(i\alpha\) and \((i+1)\alpha\) for \(s=1\), by the ordinary
columns on either side of the special residues and the wall
values \(0,Q\alpha\). For \(s=-1\) the bounds are
\((i+1)\alpha,(i+2)\alpha\). Multiplying the prefix sum by \(a\)
gives \((i+1)U-s(Zb+sT)\), proving \eqref{path} since \(T\le F<b\).
In the negative case level zero implies zero cost so far, and
level \(m\) leaves zero cost. A zero-cost column has the unique
full representation.

Every vertical tile meets each residue modulo \(a\) once.
For \(s=-1\) the first \(\rho\) residues have one extra
column in the constant term \(\beta\). For \(s=1\) and
\(\rho>0\) they have one fewer after reversing the indexing,
and the constant term has the opposite sign. The difference
of the two class sums is therefore \(\beta\) when both occur.
Their total \(mD\) gives the stated formula, also for \(\rho=0\).
\end{proof}

\subsection{One special sample}

Suppose \(s=1,\ D=1\). Write
\[
 q_i(x)=\sum_{\substack{0\le w<x\\w\equiv i\bmod a}}(\beta-V_w)
 \qquad(0\le i<a,\ 0\le x\le W).
\]
By Lemma~\ref{walk} the terminal values are \(c\) for \(i<y\)
and \(-p\) for \(y\le i<a\). When \(\rho=0\), use just the
first assertion.

\begin{lemma}\label{ordered}
For every \(x\), the integers \(q_i(x)\) are nonincreasing
in \(i\). On any consecutive sublist let
\[
              S(x)=\sum_i\min(3,\max(0,q_i(x))).
\]
In a step \(x\) to \(x+1\), \(S\) increases by at most
\(\max(0,-f_x)\). An increase of three requires \(3\mid S(x)\).
The same statements hold with \(-q_{a-1-i}\) and \(-f_x\)
in place of \(q_i\) and \(f_x\).
\end{lemma}
\begin{proof}
Let \(N_i(x)\) count active vertical tiles starting at residue
\(i\) modulo \(a\), putting \(V_W=N_i(W)=0\). Across boundary
\(x\) only coordinate \(\res xa\) can change. For \(1\le i<a\),
telescoping gives
\[
 q_{i-1}(x)-q_i(x)
       =N_i(x)+(\beta-V_x)\ind{\res xa=i}.
\]
Indeed both sides are zero at \(x=0\), and their changes on
reading column \(x\) are \((\beta-V_x)\) times the difference
of the indicators of \(\res xa=i-1\) and \(\res xa=i\).
If \(V_x>\beta\), the column is special. For \(x>0\) its
predecessor is ordinary, so all the increase is in coordinate
\(\res xa\). At \(x=0\) the indicator vanishes. This proves
nonnegativity. Only one coordinate changes per step, and
clipping it to \([0,3]\) cannot increase the size of the change.
For a rise of three, that coordinate moves from zero to three
after clipping. All earlier coordinates were already three,
and all later ones were zero. Reversing and negating preserves
order and reverses the sign of the change.
\end{proof}

\subsection{Proof of Theorem~\ref{six}}

The area permits at most \(40d+32+jH\) tiles, leaving \(24\)
empty cells. At that count take \(a=9,\ s=1,\ D=1,\ F=24,\)
\(m=3,\ \beta=5,\ \alpha=3d+4\). The other product is strictly
larger. Here \(\ell=5,\ \rho=6,\ c=3\). Use the first three
coordinates in Lemma~\ref{ordered}. At the end \(S=9\).

On reading columns let \(Z,T\) be the prefix sums in
Lemma~\ref{walk}, including zero contributions at ordinary
columns. We claim
\begin{equation}\label{nine}
             S\le 3\fl{T/9}+\res Z2 .
\end{equation}
This holds initially. In a period of nine units of \(T\) the
possible levels \(Z\) occur in the order \(0,2,1,3\), at offsets
\(0,1,5,6\) respectively. Indeed \(T\equiv5Z\bmod9\).
Within a period the only decrease of level is \(2\) to \(1\),
allowing a rise of one in \(S\) and increasing the right side by
one. For a level increase \(S\) cannot increase, but the right
side might decrease on going from an odd to an even level.
This would require the step \(1\) to \(2\) or \(3\) to a larger
even level, neither of which occurs within a period.
On crossing to a later period the right side increases by at
least two. Only \(3\) to \(0\) can need a rise of three.
Such a rise requires \(S\) previously divisible by three, so
the previous bound had at least one unit to spare.
This proves \eqref{nine}. At \(T=24,\ Z=3\) it gives \(S\le7\),
a contradiction.

For the lower bound put \(W_0=5b+1\). Use the following four
grids, with lower left coordinates and the numbers of columns
and rows of tiles as shown.
\[
\begin{array}{c|c|c|c}
\text{tile width}& (x,y)&\text{columns}&\text{rows}\\\hline
 b&(0,0)&3&8d+4\\
 b&(3b,0)&2&3d+2\\
 9&(3b,9(3d+2))&2d+1&5\\
 b&(0,8b+6)&5&2
\end{array}
\]
The third grid ends at \(W_0\) and at height \(8b+6\).
The first has height \(8b+4\), so all four fit with disjoint
interiors and give \(40d+31\) tiles. Append width \(9jb\)
using \(3d+4\) rows of horizontal tiles under five bands of
vertical tiles, contributing \(jH\) tiles. This proves the
theorem.\hfill\(\square\)

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.026cm,y=.026cm]
\definecolor{ho}{RGB}{63,108,144}
\definecolor{ve}{RGB}{177,206,214}
\definecolor{ga}{RGB}{251,202,94}
\newcommand{\gridbox}[7]{%
  \begin{scope}[shift={(#1,#2)}]
    \fill[#7] (0,0) rectangle ({#3*#5},{#4*#6});
    \foreach \i in {1,...,#5}
      \draw[white,line width=.19pt] ({\i*#3},0) -- ({\i*#3},{#4*#6});
    \foreach \i in {1,...,#6}
      \draw[white,line width=.19pt] (0,{\i*#4}) -- ({#3*#5},{\i*#4});
    \draw[black!85,line width=.29pt] (0,0) rectangle ({#3*#5},{#4*#6});
  \end{scope}}
\fill[ga] (0,0) rectangle (435,272);
\gridbox{0}{0}{31}{9}{3}{28}{ho}
\gridbox{93}{0}{31}{9}{2}{11}{ho}
\gridbox{93}{99}{9}{31}{7}{5}{ve}
\gridbox{0}{254}{31}{9}{5}{2}{ho}
\gridbox{156}{0}{31}{9}{9}{13}{ho}
\gridbox{156}{117}{9}{31}{31}{5}{ve}
\draw[black,line width=.4pt] (0,0) rectangle (435,272);
\draw (0,-5)--(0,-13) (156,-5)--(156,-13) (435,-5)--(435,-13);
\draw (0,-9)--(156,-9) node[midway,below]{\small \(156\)};
\draw (156,-9)--(435,-9) node[midway,below]{\small \(279\)};
\end{tikzpicture}
\caption{Six grids give \(423\) tiles for \(d=3,\ j=1\).
The right part is full. On the left the three gaps have
areas \(99,\ 186,\ 18\).}\label{fig}
\end{figure}

\section{Placing rows and bands}\label{geometry}

Here is the construction rule underlying the sufficiency proofs.
Use \(\alpha\) horizontal rows of height \(a\), initially below
\(\beta\) vertical bands of height \(b\). Each has a starting
abscissa for its next tile. Its phase is the residue of this
start modulo its tile width. A piece consists of consecutive
rows or consecutive bands in one phase. Start with all phases
zero. We keep each of the two lists in order.

\begin{lemma}\label{frame}
An exchange of two adjacent pieces advances a horizontal piece of height \(u\) by
phase \(w\) and a vertical piece of \(k\) bands by phase \(-w\)
if
\[
                 |w|\le b,\qquad w(u-kb)\ge0 .
\]
It costs \(w(u-kb)\) in vacant area. Suppose one action,
including a possible straight continuation, occupies a frame
starting at a multiple of \(ab\). If there are at most \(L\)
horizontal pieces and \(M\) vertical pieces, including those
isolated for the action, a width of \((4LM+2)ab\) suffices.
After the frame the two lists are back in their original order.
A sequence fits if its frames fit and the final phases are
\(\res Wb,\res Wa\) respectively.
\end{lemma}

\begin{proof}
Use the exchange of \cite[Section 3]{Band}. For adjacent
pieces choose the old horizontal and vertical ends at \(x,x+w\)
and start them in reversed order at \(x+w,x\). The congruences
have a solution for \(x\) in any \(ab\) consecutive positions.
For \(w>0\) the vertical pieces at the two ends of the joint
height are disjoint during the overlap because \(u\ge kb\).
For \(w<0\) the horizontal pieces there are disjoint because
\(u\le kb\). This gives the stated waste, also for \(w=0\).

Move the horizontal pieces above the chosen one past the
vertical pieces, starting with the highest. Move the chosen
piece past preceding vertical pieces and perform its exchange.
Retrace the list of exchanges in reverse order. All shifts
except the specified one are zero. This takes at most \(2LM\)
adjacent exchanges. For a frame starting at \(l\), begin each
run of tile width \(v\) at \(l\) plus its phase in \([0,v)\).
At exchange \(i\), starting at one, choose \(x\) in
\([l+2iab,l+(2i+1)ab)\). Even allowing the single nonzero
shift, the cuts are in increasing order, since successive
choices of \(x\) differ by at least \(ab+1\). The last cuts
precede the stated width limit. Fill the runs to the next
boundary plus their new phases, or to \(W\) in the last
frame. This convention permits merging pieces of the same
phase and splitting them on row or band boundaries. It proves
containment, separation and the waste calculation by induction.
\end{proof}

One \emph{pass} takes all horizontal rows from one phase to the
next in direction \(s\). A letter \(f\ne0\) of cost \(t\ge0\)
has \(t\equiv\ell f\bmod a\). On a pass maintain a prefix of
rows already advanced. Change its height by
\[
                          fb+st .
\]
For a positive letter take the next rows from the suffix with
shift \(s\). For a negative letter return the last rows of
the prefix with shift \(-s\). Use \(|f|\) consecutive bands
in a common phase, moving them by the opposite shift. If the
pass stays in \eqref{path} and ends at \((m,F)\), each height
is an integral number of rows, has the required sign since
\(t\le F<b\), and the waste is exactly \(t\). Completing \(D\)
passes gives the desired horizontal phases and costs \(DF\).
A single letter on the same group of rows can implement
\(w\) copies at once, for \(1\le w\le D\), with both shifts
and the cost multiplied by \(w\). The proofs below check
the phases also when different passes are interleaved.

Throughout we measure displacement of vertical bands in direction
\(-s\), so that the target distance on each is \(\rho\).
For a group of two bands, a paired advance of length \(w\)
uses \(w\) letters of size two. A return subtracts
from the distance. Distances are compared modulo \(a\).

\subsection{Indexing convention}

If an action has a positive integral length \(w\) to distribute
over successive demands for groups of bands, intersect two
partitions of the same interval, one into action lengths, one
into demands. Keep separate lists for each kind of action.
An intersection gives one exchange, with the same size and
direction and the intersection length as shift magnitude. The
moving rows stay in one phase, and the same holds on each group
of bands during a demand. In particular, splitting cannot change
the total cost. Reserve one frame per action and one for each
demand ending during the action, including an end coincident
with the end of the action. A spare frame at a coincidence
uses straight continuation.

In our uses the actions consist of a bounded number of short
words with binary repetition counts. Within a repeated word
the starting row of an action may drift by one row per copy.
Each demand list consists of a bounded number of runs of
consecutive equal-sized groups with equal demand per group.
For a given action index one obtains the amount already used
in each list by multiplying full repetition counts and adding
the contribution of a prefix of one word. Division in each
demand run gives the number of completed groups and the
progress within the next. Thus the first frame of an action
is indexed from zero by the number of preceding actions plus
the number of completed demands. Binary search finds the
action of any frame. The offset gives the current demand or
the spare slot. We specify below how to recover the two lists
of phases at that index.

\section{Two to three long sides}\label{middle}

Assume \eqref{height}--\eqref{board}, equality admissible,
\(2\le\beta<a\) and \(2b<U<3b\).
Thus \(m=2\) for \(s=1\) and \(m=3\) for \(s=-1\).
In \eqref{charges} set
\begin{equation}\label{pair}
 u=\max(0,cy),\quad d=\max(0,u-jD),\quad
 L=\rho\fl{p/2}+y\fl{\max(0,-c)/2}.
\end{equation}
These letters are local to the present test. The
\emph{whole-group test} requires \(\beta\) bands to accept
units of size \(m\) as follows.
\begin{equation}\label{whole}
 m\le\beta,\qquad
 \begin{cases}
 a\mid D,&\rho=0,\\
 m\mid\beta,\quad D-(\beta/m)\rho\in a\N,&\rho>0 .
 \end{cases}
\end{equation}

\begin{theorem}\label{pairtest}
The following mutually exclusive tests are necessary for
equality for the sign. Passing any applicable test gives a
packing of waste \(DF\) for \(W\ge800a^3b\).
\begin{enumerate}
\item If \(j<0\) and at least one of \(m=2,\ j=-2,\ 2\ell<a\)
holds, use \eqref{whole}.
\item If \(j\ge0,\ 2\ell<a\), require
\[
 y\ce{\max(c,0)/2}\le jD\quad(m=2),\qquad
 u\le jD\quad(m=3).
\]
\item In the remaining cases \(2\ell>a\). Require
\begin{equation}\label{capacity}
 d\le L,\qquad u\le
 \begin{cases}
    2(j+1)D,&m=2,\\
    (j+2)D,&m=3 .
 \end{cases}
\end{equation}
\end{enumerate}
The tests, certificates and indexed grids have the complexity
in Theorem~\ref{main}. No lower bound on \(b\) beyond \(b>a\)
is needed here.
\end{theorem}

\begin{proof}[Necessity]
For \(m=3\) a step of size three can occur only as the entire
nonzero part of its sample, by the strict interior levels in
Lemma~\ref{walk}. All other nonzero steps are \(1,2,-1\).
A two can occur only as first or last nonzero step. For
\(m=2\) all nonzero steps belong to \(\{1,2,-1,-2\}\).

Write \(t_x=\ell f_x+a j_x\), so that a special sample has
\(\sum j_x=j\). If \(2\ell<a\), on samples without a three
each \(j_x\) is nonnegative, and every negative step uses at
least one. Thus \(j<0\) forces whole threes. For \(j\ge0\),
each negative class total \(-c\) needs at least \(\ce{c/2}\)
negative steps for \(m=2\) and at least \(c\) for \(m=3\).
Samples consisting of a three cannot contribute any.

Now suppose \(2\ell>a\). In a sample without a three let
\(r\) denote the sum of magnitudes of negative steps and
\(l\) the number of twos. Each two can save one unit of
\(j_x\) and the negative steps together use at least \(r\)
units. Hence
\[
               r\le j+l,\qquad 2l\le m+r .
\]
For \(m=2\) we get \(r\le2(j+1)\), and \(j=-1\)
requires exactly one two and no other nonzero step.
For \(m=3\), \(l\le2\) implies \(r\le j+2\).
If \(j=-2\), this would require \(r=0,l=2\), impossible.
There are no smaller values of \(j\) since \(F>0\).
When every sample is a whole step, \(m\le\beta\) is needed
for \(s=-1\) and holds by hypothesis for \(s=1\).
All class sums must be nonnegative multiples of \(m\).
For \(\rho=0\) they are all \(mD/a\).
For \(\rho>0\) their difference is \(\beta\) and
\(-c=(mD-\beta\rho)/a\). This gives \eqref{whole}.

In case 3 at least \(u\) negative units are needed across
the samples, proving the second inequality of \eqref{capacity}.
Delete the \(x\) samples consisting of a three. In an
\(a\)-residue class of original sum \(S\), write \(x_i\)
for its number of deleted threes, \(l_i\) for the remaining
twos and \(r_i\) for the negative magnitude. Then
\[
 l_i-r_i\le
 \begin{cases}
 \fl{S/2}-x_i,&S\ge0,\\
 S-x_i,&S<0 .
 \end{cases}
\]
Indeed \(2l_i-r_i\le S-3x_i\). Sum the class inequalities
and the sample inequalities to obtain
\[
           -j(D-x)\le\sum_i(l_i-r_i)\le L-u-x.
\]
Since \(j\ge-1\), this proves \(d\le L\).
\end{proof}

\subsection{Whole movements and single advances}

For \eqref{whole} take all \(\alpha\) rows together.
Use groups of \(m\) bands advancing \(\rho\) each when
\(\rho>0\). Give the extra multiple of \(a\) to one group,
using just one group for \(\rho=0\). The total displacement
of the rows is \(sD\), the waste \(DF\).

If \(j\ge0,\ c\le0\), use \(m\) separate advances across
individual bands with displacement \(sD\). Each group of
rows has height \(b+s\ell\), with \(sja\) added to the last.
These are positive multiples of \(a\) by \(F<b\) and sum to
\(U\). Give each band \(\rho\) steps, with the extra \(-ca\)
steps on the first. The two totals are \(mD\).

If \(c>0\) and either case 2 holds or \(d=0\) in case 3,
take return groups of size at most \(R\), where \(R=2\)
in case 2 with \(m=2\) and \(R=1\) otherwise.
Then \(R\ell<a\) and \(y\ce{c/R}\le jD\).
The construction of \cite[Theorem 5.2]{Band} works with
this choice of \(R\). To recall it, give each of the first
\(p\) bands \(\rho\) individual forward steps. Group the last
\(c\) in packets of \(R\) with one possible smaller remainder.
Each packet returns \(y\) times. Use at most \(j\) returns
per pass, filling earlier passes first and taking packets in
order. Start with one forward step if \(m=3\). For each
return of size \(r\) take \(r\) forward steps, then the return.
These use cost \(a\) in all, since the return costs \(a-r\ell\).
Finish with the remaining forward steps, adding \(a\) to
the last cost per unused return allowance. The permitted levels
in Lemma~\ref{walk} hold throughout and the total forward
demand is \(p\rho=mD+cy\). This proves the construction
directly, including the choice \(R=1\) for \(m=2\) at
\(2\ell>a\).

\subsection{Pairing the advances}\label{batch}

It remains to handle case 3 with \(d>0\). All letters
\(1,2,-1\) now have costs \(\ell,2\ell-a,a-\ell\),
respectively. First take \(c>0\), so
\[
             d=u-jD,\quad u=cy,\quad
             p\rho=mD+u,\quad d\le\rho\fl{p/2}.
\]
We need \(d\) pairs, \(p\rho-2d\) individual advances and
\(u\) individual returns. We give the order on the rows
first. In each displayed word multiply the shifts of all
letters by the indicated width. A zero width omits the
word. Write \(b=ga+\res ba\).

\emph{Negative sign.}
Here \(d\le2D\), \(\alpha=3g-j\), and the signed changes of
prefix length in rows for \(1,2,-1\) are \(g,2g+1,-(g+1)\).
If \(d\le D\) then \(j\ge0\). Use successively
\[
\begin{array}{c|l}
 \text{width}& \text{word}\\\hline
 d&2,-1,(1,-1)^j,1,1\\
 D-d&1,(1,-1)^j,1,1 .
\end{array}
\]
Each line is a complete pass with the indicated common shift.
The levels stay at one or two until the last letter.
For \(d>D\), put \(Y=d-D\).
Start with \(2\) at width \(D\). If \(j\ge0\), follow it
at the same width by \(-1,(1,-1)^j\). A prefix of \(g-j\)
rows has now moved, leaving \(2g\) rows. On the latter do two
successive single advances at width \(D-Y\). Use the first
\(g\) of the same \(2g\) rows for another advance at width \(Y\).
They now agree with the moved prefix. Return its last \(g+1\)
rows at width \(Y\), making them agree with the last \(g\)
rows of the stack. Finish these \(2g+1\) rows by a two at
width \(Y\). The prefix lengths are legal since
\(F=3\ell+ja<b=ga+\ell\) gives \(g-j\ge2\).

For \(j=-1\), after the initial two there are \(g\) rows
left. Advance them at width \(D-Y\), return the last \(g+1\)
rows of the initial two at width \(Y\), and finish these
\(2g+1\) rows by a two at width \(Y\).
In both subcases the initial pairs have total length \(D\),
the final ones \(Y\), with all individual advances between.
The returns have total length \((j+1)D+Y=u\).

\emph{Positive sign.}
Here \(j\ge0\), \(d\le(j+2)D\), \(\alpha=2(g+1)+j\),
and the changes for \(1,2,-1\) are \(g+1,2g+1,-g\).
If \(d\le D\) the words are
\[
\begin{array}{c|l}
 d&2,(-1,1)^{j+1}\\
 D-d&1,1,(-1,1)^j .
\end{array}
\]
For \(d>D\), write \(d=vD+x,\ 0\le x<D\).
At width \(D\) do \(v-1\) copies of \((2,-1,-1)\).
Each leaves one additional row advanced by \(D\).
Let \(l=v-1\) be the new prefix length. If \(x=0\), use
\(2,(-1,1)^{j+2-v}\) at width \(D\) and finish.

Suppose \(x>0\), so \(v\le j+1\).
Do \((2,-1,-1)\) at width \(x\), leaving row \(l\)
advanced by \(x\), with rows numbered from zero.
Advance the \(2g+1\) rows starting at \(l+1\) by \(x\)
with a two. The \(2g+1\) rows starting at \(l\) now agree.
Do a two there at width \(D-x\).
At this point \(l+2g+1\) rows are advanced by \(D\), followed
by one advanced by \(x\). Return the last \(g\) rows of the
prefix at width \(D-x\). They agree with the next row, so
one forward letter at the same width extends the prefix by
one. Finish with \((-1,1)^{j+1-v}\) at width \(D\).
Thus all pairs precede the individual advances. Their total
length is \(d\), and the return length is \(jD+d=u\),
also when \(x=0\).

In these constructions all rows end in phase \(sD\).
Counting the individual advances in the displayed constructions
gives \((m+j)D-d\), or \(mD+u-2d\). For example in the last
case the count is \((j+2-v)D-x\). Thus the cost is
\[
            \ell(mD+u)-ad+(a-\ell)u=DF.
\]

\emph{Allocating bands.}
Use the first \(p\) bands for advances and the remaining \(c\)
for returns. Give each returning band \(y\) units in order.
Pair consecutive advancing bands from the beginning, with
capacity \(\rho\) per pair. Lay out these capacities as a
single interval. Put the initial pairs at its beginning,
then the final pairs, if any. On each band use individual
advances for the difference between \(\rho\) and its paired
amount, in band order. Both members of a pair have the same
individual total, so they agree again before any final paired
advance. This assignment is possible because the initial and
final parts are separated by all the individual advances.
The exchanges therefore have the common phases needed by
Lemma~\ref{frame}.

\subsection{An extra circuit}

If \(c\le0\) and \(d>0\) in case 3, then \(m=3,\ j=-1\)
and \(d=D\). Put \(B=-c,\ E=a\fl{B/2}\), and
\[
                   L_0=E+\rho\fl{\beta/2}.
\]
The total magnitude \(3D=\beta\rho+aB\) calls for \(D\)
pairs and \(D\) individual advances. If \(D\le L_0\),
use \((2,1)\) at width \(D\). Give the first pair capacity
\(E+\rho\) and each other disjoint pair \(\rho\).
Allocate \(D\) pairs at the beginning of this list. Complete
the advances individually as before, including \(\rho\) on
any odd last band, and add \(a\) individual units on the last
band when \(B\) is odd. This pays exactly \(B\) extra circuits.

Otherwise \(L_0<D\le L\). Since
\(L-L_0=\rho\ind{B,\beta\text{ both odd}}\), both are odd
and \(x=D-L_0\) satisfies \(1\le x\le\rho\).
Use \((2,1)\) at width \(D-x\), then \((1,2)\) at width \(x\).
Index bands from zero. Pair \(0,1\) initially for \(E+\rho\)
and the bands from \(3\) onwards in consecutive pairs for
\(\rho\) each. This uses \(L_0\). Individually advance band
\(1\) by \(a-x\) and band \(2\) by \(\rho-x\).
These two bands now agree modulo \(a\). Advance them together
by \(x\) for the final pair. The total individual advance is
\(D\) by \(3D=\beta\rho+aB\), and every band ends at distance
\(\rho\) modulo \(a\). In both cases the row heights for a
one and a two sum to \(U\) and the waste is \(DF\).

\subsection{Size and verification of Theorem~\ref{pairtest}}

The whole and single constructions use \(O(a)\) exchanges
except for the return scheme quoted from \cite{Band}. There
each pass has a starting index given by the number of completed
passes times \(m\), plus the number of returns so far and
their summed sizes. After \(i\) passes there have been
\(\min(ij,y\ce{c/R})\) returns. The first \(y\fl{c/R}\)
returns have size \(R\), the rest have the remainder size.
This gives the summed sizes by two products. Binary searches
first locate the pass and then the return block in it.
The prefix height changes by \(sa\) per completed block.
The numbers of advances and returns already used give the band
positions by division by \(\rho\) and \(y\).
There are at most \(\beta(a-1)\) frames of width \(160ab\)
as in \cite[Section 5]{Band}.

For the paired constructions, the initial and final pairs,
the single advances and the returns are four separate lists
in the indexing convention of Section~\ref{geometry}.
For \(c>0\) the number of actions before splitting is at most
the total unit length, bounded by \(p\rho+cy\le\beta(a-1)\).
There are at most \(2\beta\) band demands since the two
lists of pairs together contain at most \(2\fl{p/2}\) entries.
For \(c\le0\) there are at most four actions and \(2\beta+1\)
demands even with the extra circuit. Take width \(800ab\)
per frame. This fits in \(800a^3b\) since
\(\beta(a+1)\le a^2-1\) and \(2\beta+5\le a^2\).
For the earlier whole or single movements without returns,
one group of rows at a time is matched to consecutive band
demands. There are at most \(m+\beta\) frames, each with
at most four pieces of each orientation, also within this width.
Equivalently use the implementation of \cite[Theorem 3.2]{Band}.
It can separate the extra full laps into one initial turn
and reserve two end regions, using at most
\((m+\beta+1)160ab+4ab\) in all.

Here are details on the pieces within a frame. In all repeated
words \((1,-1)\), \((-1,1)\) and \((2,-1,-1)\), a whole copy
changes the prefix by one row with the indicated drift. The
effect of any number of complete copies is one interval of
row indices with a common phase increment. For the negative
drift, the rows removed from the advanced prefix are those
receiving the opposite increment. The other actions are already
a bounded list. Before an action the rows are a prefix and
suffix of constant phases, except possibly for an intermediate
piece in the two partial-width constructions. In particular
in the positive construction the only extra piece is the row
or interval advanced by \(x\), and in the negative construction
it is the part advanced by \(D-Y\). Isolating the action and
applying a partial shift adds at most two boundaries. Six
horizontal pieces suffice.

On the band list begin with the disjoint pairs. Mark the
ends of the first pair and of the paired region, the end of
the advancing bands and both ends of a pair at either of the
two cutoffs for initial and total paired amounts. Together
with the two walls and a possible last singleton this uses
at most eleven cut positions. On these runs the assigned
amounts per group in each list are constant. The exceptional
assignment with overlapping pairs only needs the first three
bands isolated. Taking prefixes of the four lists adds at
most two endpoints each, including any partial demand.
Two more isolate the current group. Thus at most twenty
vertical pieces suffice. Adding the phase increments on
these intervals modulo the relevant tile width recovers the
lists. Lemma~\ref{frame} applies. The bounds and the indexing
prove the last claims of Theorem~\ref{pairtest}.

\subsection{Why combine the passes?}

\begin{example}\label{interleaving}
Take \(a=7,\ b=25,\ H=163,\ W=7qb-2\), with
\(W\ge800a^3b\). Then \(s=-1,\ m=3,\ \beta=4,\ D=2,\)
\(F=12,\ \ell=4,\ j=0,\ \rho=5,\ c=2\).
The test gives \(u=d=4\), \(L=5\), so the construction
attains the bound. Consider the more restrictive prescription
of completing the two unit passes in sequence, with one band
movement per letter. In such a prescription both passes
would need two returns and two twos each, by the inequalities
in the necessity proof. The only possible nonzero word
on either is
\[
                         2,-1,1,-1,2 .
\]
Indeed both twos must be at the ends and the intermediate
levels must alternate.

Count each moved band separately on the seven phase edges
\(i\) to \(i+1\), cyclically. Conservation gives the net
forward counts \(2,2,2,2,2,-2,-2\), since the first five
exceed the last two by four and the sum is six.
The four returns are all needed on the last two edges.
The initial two exhausts the first edge. The next single
advance must use one of those same two bands at phase one.
This separates them at phases one and two. Neither can return,
and the last two of the first pass cannot move. Combining
the passes avoids this restriction. This example concerns
the order in an exchange construction, while
Example~\ref{lost} below excludes actual packings.
\end{example}

\begin{example}\label{binary}
For any \(t\ge3\) let
\[
 \begin{split}
 a&=6t,\quad b=4a^3+a-1,\quad F=(9t-1)a-3,\\
 W&=(800a^4+2t)b-t,\qquad H=(a+2)b-F .
 \end{split}
\]
Here \(s=-1,\ m=3,\ \beta=a-1,\ \ell=a-1,\ j=9t-4\)
and \(\rho=y=p=3t,\ c=3t-1\).
The equalities \(a\mid 3b-F\) and \(a\mid\beta\rho-3t\)
give the filling and admissibility. We have \(D=t,\ d=t\),
and \eqref{capacity} holds. Thus the optimum is
\((WH-tF)/(ab)\). There are \(2j+4\) actions. The single
initial paired demand is shorter than \(\rho\), so all
\(p\) advancing bands also have individual demands.
Together with the \(c\) return demands this gives exactly
\(24t-4\) frames with the padding convention of
Section~\ref{geometry}. For \(t=2^k\) all five inputs at
the optimum and the frame count are exponential in \(k\).
No lower bound on the size of other descriptions is asserted.
\end{example}

\section{One extra occurrence and three levels of advance}
\label{one}

Now take \(s=1,\ m=3,\ D=1,\ F+1<b\) in
\eqref{height}--\eqref{board}, with \(1\le\beta<a\) and
equality admissible. Then \(0\le c<\beta\), since
\(\beta\rho\equiv3\bmod a\) and \(a\ge4\).
In particular \(0<\rho<a\) and
\[
                        p\rho-cy=3 .
\]
Call the letters of the special sample positive or negative
according to the sign of \(f_x\).

\begin{proposition}\label{outer}
When \(3\ell<a\), the necessary condition for equality is
\[
                  \fl{F/a}\ge y\ce{c/3}.
\]
When \(3\ell>2a\), it is
\[
                  \fl{F/a}+1\ge\rho\ce{p/3}.
\]
Each is sufficient for \(W\ge800a^3b\).
\end{proposition}
\begin{proof}
At the low end, \(t_x=\ell f_x+a j_x\) with \(j_x\ge0\)
and \(j_x\ge1\) on every negative step, since \(|f_x|\le3\).
Use the negative classes as in Section~\ref{middle}.
Take three forward singles, then return each negative packet
of at most three and refill to level three by single advances.
Group the \(c\) bands in threes with one possible remainder
and return each group \(y\) times. Use \(p\rho=3+cy\)
forward steps in band order.

At the high end put \(\tau=a-\ell\). Write
\(t_x=-\tau f_x+a j_x\) with \(j_x\ge0\) and
\(j_x\ge1\) on every positive step. Now \(\sum j_x=\fl{F/a}+1\).
Count the positive classes. For sufficiency group the \(p\)
bands in threes with one possible remainder, each advancing
\(\rho\) times. Before advancing a group of size \(k\) from
level \(Z\), return \(\max(0,Z+k-3)\) bands one at a time.
This leaves the new level equal to the lesser of three and
the cumulative positive magnitude. There are exactly \(cy\)
returns, allocated to single bands in order.

In both cases take the least nonnegative costs of the letters,
adding all unspent cost to the last forward step, a multiple
of \(a\) in extra cost. The level is always in \([0,3]\)
so \eqref{path} holds. The words use runs of equal groups and
single steps. The change from an initial or final partial
refill to full refills can be found by subtracting at most
three units of movement. The general frame bound below applies.
\end{proof}

\subsection{The two middle ranges}

In this section use \(M,N\) for numbers of bands, \(X,Y\)
for distances and \(\delta\) to specify direction. Set
\[
\begin{array}{c|c|c|c|c|c|c}
  &\delta & \lambda&M&N& X&Y\\\hline
 a/2<\ell<2a/3&1&\ell&p&c&\rho&y\\
 a/3<\ell<a/2&-1&a-\ell&c&p&y&\rho
\end{array}
\]
Let a transformed letter be \(g=\delta f_x\). Its cost is
congruent to \(\lambda g\) modulo \(a\), where
\(a/2<\lambda<2a/3\). Use the transformed level \(Z\)
when \(\delta=1\), and \(3-Z\) otherwise. Thus a positive
letter in the new convention increases this level by its
size. The path goes from \(0\) to \(3\) for \(\delta=1\)
and from \(3\) to \(0\) for \(\delta=-1\). Its class sums
are \(M\) on \(X\) classes and \(-N\) on \(Y\) classes.
Define
\begin{equation}\label{data}
 \begin{split}
 P&=MX,\qquad R=NY,\qquad P-R=3\delta,\\
 u&=X\fl{M/2},\qquad v=Y\fl{N/3},\\
 F&=3\delta\lambda+(h-2\delta)a .
 \end{split}
\end{equation}
Thus \(h=\fl{F/a}+\ind{\delta=1}\).

\begin{theorem}\label{order}
A necessary condition for equality is \(h\ge H_*\), where
\begin{equation}\label{ordercond}
 H_*=\max\left\{
 \ce{\frac{P-u}{2}},\quad P-\delta-u-v,\quad
 (Y+\delta)\ind{N=3}\right\}.
\end{equation}
This is sufficient for \(W\ge800a^3b\).
The tests in this section, their certificates, and access
to grids have the complexity in Theorem~\ref{main}.
\end{theorem}

\begin{proof}[Necessity]
Write the cost of a letter as \(\lambda g+aj_g\), counting
occurrences separately. For \(-3\le g\le3\),
\[
                    j_g\ge\max(-g/2,-2g/3).
\]
This follows by rounding up \(-\lambda g/a\).
On each class sum first, then round up. The \(X\) positive-side
classes together require at least \(-u\), and the other
classes at least \(R-v\). Thus \(h-2\delta\ge R-v-u\).

For the other bounds use the order of the prefix sums.
For each \(0\le T\le F\), there is at most one
\(Z\in[0,3]\) with \(T\equiv\ell Z\bmod a\).
List all such points in increasing \(T\). The true prefix
sequence occurs as a subsequence, allowing repetitions at
zero cost. The consecutive differences of transformed levels
in the full list are
\begin{equation}\label{words}
\begin{array}{c|l}
 1 &(2,-1,2,-3)^{h-1},2,-1,2\\
 -1&-3,(2,-1,2,-3)^h .
\end{array}
\end{equation}
Indeed the original levels in one period occur as \(0,2,1,3\)
in the first case and \(0,3,1,2\) in the second. Stop at \(F\)
with original level three. Every true letter is the sum of
a consecutive part of the indicated list. Give its entire
part to its residue class. Each class of sum \(M\) must
receive at least \(\ce{M/2}\) twos. There are \(2h\) of them.
This proves \(2h\ge P-u\).

Suppose \(N=3\). Take the first \(Y\) entries of \(q\)
in Lemma~\ref{ordered} when \(\delta=1\), and the first \(Y\)
of its negated reversal otherwise. The clipped sum \(S\)
must rise from zero to \(3Y\). Process the refined list
\eqref{words} with an upper bound \(z\) on \(S\), initially zero.
At a two leave \(z\) unchanged. At a minus one increase it
by one. At a minus three replace it by
\[
                        z+2+\ind{3\mid z}.
\]
This last function is nondecreasing on the integers. These
rules suffice for any grouping into true letters. Indeed the
rise is at most three, and a rise of three requires a previous
multiple of three. If the part has a minus three, this is
covered by the displayed function. Otherwise the number of
minus ones bounds the rise. Applying the rules in order yields
\(3(h-1)+1\) in the first case and \(3(h+1)\) in the second.
This gives \(h\ge Y+\delta\), as claimed.
\end{proof}

\begin{example}\label{lost}
Take any even \(t\ge2\) and put
\[
 a=5t-1,\quad b\equiv2t\bmod a,\quad
 W=(qa-4)b+1,\quad H=8b+F,\quad F=(3t/2)a-t-1 .
\]
Take \(q\ge1,\ b>F+1\). The lengths are coprime, and
\(\ell=3t-1,\ \beta=5,\ m=3,\ \rho=3t,\ c=3\).
Indeed \(3b+F\) is divisible by \(a\) and is less than \(ab\),
and \(5\rho-3=3a\) gives admissibility.
Here \(h=3t/2,\ M=2,\ N=3,\ Y=2t-1\). Even the individual
entries of the refined list can be assigned to give the exact
class sums if order is ignored. Use one two in each of the
\(3t\) positive classes. Put three minus ones in each of \(t/2\)
negative classes and a minus three in each remaining class.
Yet \(h<Y+1=2t\). Thus a test retaining these totals but
ignoring order admits a false positive for every \(t\).
Theorem~\ref{six} is the case \(t=2\).
\end{example}

\section{Realizing the ordered test}

We prove sufficiency in Theorem~\ref{order}. Use \(M\)
bands for the positive transformed letters, each travelling
distance \(X\) in direction \(-\delta\) modulo \(a\). Use
the other \(N\) bands for the negative letters, each travelling
distance \(Y\) in direction \(\delta\). Both sets finish at
\(\res Wa\). We shall keep the transformed level in \([0,3]\)
and use only
\[
                           1,\quad 2,\quad -1,\quad -3.
\]
For now aim at \(h_0=H_*\). Let \(d,r\) count twos and minus
threes, respectively. With the least residue costs, we need
\begin{equation}\label{count}
                h_0=P-\delta-d-r .
\end{equation}
In fact the twos save \(d\) in the sum of the \(j_g\), and the
negative letters use \(R-r\). Once the order is established,
convert back by multiplying letters by \(\delta\).
All the words end in an original positive letter.
Add \((h-h_0)a\) to its cost. This gives total cost \(F\),
and the original prefix heights stay within \eqref{path}.

Take
\[
 r=\min(v,h_0-\delta),\qquad
 d=P-\delta-h_0-r .
\]
For \(\delta=1\) one has \(P\ge3,\ h_0\ge1\).
A block in what follows takes the transformed level from zero
to three. Separate successive blocks by a minus three.
For \(\delta=-1\) put a minus three at both ends as well.
Thus \(r\) such negative letters allow \(r+\delta\) blocks.
If \(\delta=-1,\ r=1\), the zero-block version is a single
minus three. We handle a path with \(\delta=-1,\ r=0\)
separately.

\subsection{Using all available triples}

Suppose \(h_0>v+\delta\). Then \(r=v,\ d=u\).
Indeed if \(\ce{(P-u)/2}>v+\delta\), then
\(P-u\ge2(v+\delta)+1\) and the second term in
\eqref{ordercond} is at least the first. The third could
not give strict excess when \(N=3\), since \(v=Y\).
Use disjoint pairs on the positive side, each advancing
\(X\) times, and one singleton if needed. On the negative
side use disjoint triples, each for \(Y\) steps, and at most
two singleton bands. Within each type of letter fill these
demands in band order.

If \(\delta=-1,\ r=0\), start at level three. Before each
positive letter take as many minus ones as its magnitude,
then finish with three more minus ones. If \(\delta=-1\)
and \(v=1\), then \(Y=\rho=1,\ 3\le N=p\le5\).
Since \(M=c,\ \beta\rho=3+ca,\ \beta<a\), this forces
\(c=0,\ \beta=3\), giving \(h_0=0\). Thus the latter case
does not arise under the strict inequality.

In all other cases here \(B=r+\delta\ge1\).
Put \(J=R-3r\), the number of minus ones. Give one to each
of the first \(\min(J,B-1)\) blocks and the remainder to the
last block. A block assigned \(\nu=2l+\epsilon\) minus ones,
where \(\epsilon\) is zero or one, can use
\[
              (2,-1,-1)^l
              \quad\text{followed by}\quad
              \begin{cases}
                 2,1,&\epsilon=0,\\
                 2,-1,2,&\epsilon=1 .
              \end{cases}
\]
All levels are legal. The number of twos available is
\(\min(\fl{P/2},P-2B)\), since \(P=3B+J\).
For \(J\le B\) it is \(B+J\), and for \(J>B\) all
but possibly the last block use only twos for positive
letters. The count is at least \(u\) by \(h_0=P-\delta-u-v>B\).
Replace any twos beyond the first \(u\) by two single steps.
This realizes \eqref{count}.

\subsection{Splitting some triples}

Suppose \(h_0\le v+\delta\). Then \(r=h_0-\delta\).
Set \(x=P-3h_0\). We have
\[
        0\le x\le h_0,\qquad d=h_0+x\le u .
\]
Indeed \(3h_0\le3v+3\delta\le R+3\delta=P\) and
\(2h_0\ge P-u\ge P/2\). Use \(h_0\) blocks, beginning
with \(x\) copies of \((2,-1,2)\) and continuing with
\(h_0-x\) blocks alternating \((2,1),(1,2)\) in this order.
Use the prescribed separating and end triples.
The positive magnitude is \(3h_0+x=P\) and the negative
magnitude is \(3r+x=R\). This includes the zero-block case.

On the positive side, besides the \(d\) twos there are
\(P-2d\) singles. In the sequence of positive letters
the first \(2(u-d)\) singles occur in adjacent pairs,
because of the alternating blocks. Treat each such pair
as an advance of both members of a pair of bands, using
one member per letter. In chronological order give all
\(u\) pair advances, combined or separate, to successive
disjoint pairs for \(X\) advances each. Any remaining
singles go to the last unpaired band. This maintains the
required common phases even when a negative letter intervenes.

For the negative side write \(N=3k+e,\ 0\le e<3\), and put
\(s_0=kY-r\). We must replace \(s_0\) triple advances by
three single advances each. Since \(x=3s_0+eY\le r+\delta\),
\begin{equation}\label{split}
                   4s_0\le(k-e)Y+\delta .
\end{equation}
If \(k=0\), then \(s_0=0\). If \(k=1\) and \(e>0\)
the same follows from \eqref{split}. For \(N=3\) it follows
from the order term \(h_0\ge Y+\delta\). For \(k\ge2\)
we have \(2s_0\le(k-1)Y\), using integrality for \(k=2\).
Thus when \(s_0>0\) we have \(r\ge Y+s_0\).

Write \(s_0=lY+w,\ 0\le w<Y\). Use \(l\) whole groups
of three as single bands, together with the \(e\) remainder
bands. If \(w>0\), select one further triple. Give it the
first \(3w\) negative single letters, cycling through the
three members in order. Every three such letters restore
their common phase. For this group forbid the two triple
positions lying strictly within each of those sets of three
singles. There are exactly two, because the blocks with a
minus one come first and there is one triple between blocks.
At least \(r-2w\ge Y-w\) triple positions remain. Give
this group the first \(Y-w\) of them. Use the other triples
in order on untouched groups and the remaining negative
singles in order on the single bands. The total number
of individual advances across this side is \(NY\), and
the prescription gives \(Y\) on each band. No triple
advances while its phases differ.

\subsection{Cost of indexing}

In both constructions there are a bounded number of runs
of repeated short words. In the first construction splitting
twos at one cutoff only changes a bounded number of runs.
In the second, the alternation has period two. For a given
letter index, division determines its run and the preceding
counts of each letter. These give the exact horizontal
prefix height by summing \(fb+t\) with multiplicities.
In the case of a split triple, ignore the initial triple
if \(\delta=-1\) when counting forbidden slots. Of the next
\(3w\) slots, the first two in each successive three are
forbidden to that group, truncated when there are fewer slots.
This gives the number of available slots in any prefix by
one division with remainder. On the positive side count a
completed pair of singles as a pair advance, recording a
possible first single separately. All endpoints on both
sides are now obtained by divisions by \(X,Y\) and by three.

To bound the frame width, the horizontal list has at most
three pieces since the moving group is adjacent to its
prefix cut. On the band list each of the positive pairs,
negative triples and negative single bands in order uses
at most three cut positions for its completed, partial and
untouched portions. A partial positive pair may also have
one member ahead. A split triple needs at most four endpoints.
Allow two further positions for a last singleton, the two
walls, the division of the lists and two endpoints for the
current group. Thus even \(24\) pieces suffice. The outer cases
in Proposition~\ref{outer} have only whole groups and a possible
remainder on one side and singles on the other. A frame of
width \(320ab\) suffices by Lemma~\ref{frame}. At most
\(P+R\le\beta(a-1)\) letters are used, including in the outer
cases with \(P,R\) taken as the two magnitudes. This proves
sufficiency and the indexing assertions of Theorem~\ref{order}.

\section{Deciding every requested count}\label{finish}

\begin{proof}[Proof of Theorem~\ref{main}]
If \(\beta\le1\) in part 1, apply \cite[Theorem 1.1]{Four},
since \(H<4b\). In all other cases \(1\le\beta<a\),
\(H<3ab\), and \(\alpha\ge\fl{b/a}+a\beta\), since
\(U>2b\) and \(\fl{b/a}\ge4a^2\).

Take a sign minimizing the product \(DF\), positive in a tie
or when \(b\mid W\). The following correction facts from
\cite[Sections 5 and 6]{Turns} specify exactly what is needed
from the earlier constructions. If \(D=0\), or if
\begin{equation}\label{partition}
      m=\sum k_i,\qquad 1\le k_i\le\beta,\qquad
      \sum\res{\ell k_i}a\le F ,
\end{equation}
then every admissible waste \(DF+be\) with \(1\le e\le a\)
is attainable. Here admissible means congruent to \(WH\)
modulo \(ab\). In \eqref{partition} use decreasing sizes
against nested initial sets of bands with displacement \(sD\).
Height \(k_i b+s\res{\ell k_i}a\) per group, with \(s\)
times the unused allowance added to the last, gives the
horizontal phases at cost \(DF\). With \(D=0\) omit these
moves. The closed sequence of exchanges in \cite[Section 5]{Turns}
then uses \(\fl{b/a}+a\beta\) rows to finish the vertical phases
at cost \(be\), restoring all horizontal phases.
Proposition 6.1 and Theorem 6.3 there give the width and
direct indexing bounds under our size conditions.

Consequently start at \(e=\res{(WH-DF)/b}a\).
If it is positive, the optimum is \((WH-DF-be)/(ab)\).
If it is zero, test equality and on failure use \(e=a\)
in this formula. With \(D=0\) perfect tiling requires
\(a\mid W\) or \(a\mid H\) by the bar bound at \(a\).
The former suffices using the filling of \(H\), and the
latter using horizontal tiles. For \(D>0\), part 1
uses Theorem~\ref{pairtest} for each minimizing sign.
Part 2 has a strictly minimizing positive sign and uses
Proposition~\ref{outer} or Theorem~\ref{order}.

It remains to treat failure of \eqref{partition} for \(D>0\).
Since \(k_1=m\) works if \(m\le\beta\), the remaining cases
have \(m=3,\ \beta\in\{1,2\}\).
In part 2 the least cost of a partition is \(3\ell\)
for \(\beta=1\) and \(\ell+\res{2\ell}a\) for \(\beta=2\).
Equality is impossible. Indeed each vertical tile meeting
a special column touches at least one neighboring ordinary
column since \(D=1,\ a>1\), so \(V_x\le2\beta\).
For \(\beta=1\) at least three positive ones are required.
For \(\beta=2\), if \(2\ell<a\) the failed test implies
\(F=3\ell-a<\ell\). If \(2\ell>a\) it implies
\(F=3\ell-2a<2\ell-a\). Neither allows a positive step.
Here \(F<3a\), and the construction with one extra multiple
of the shift in \cite[Section 5]{Turns}, at \(D=1\),
gives horizontal phases at cost \(F+b\), with enough movement
to finish directly if admissible. It also permits a further
positive correction by the closed sequence. Thus the least
admissible \(e\ge1\) is attained.

In part 1 only \(\beta=2,\ s=-1\) remains.
The smaller product is strict since ties were assigned to
the positive sign. Put \(C=b-D\), and let
\[
 L=\min_{i=1,2}\res{ib}a=\res{kb}a,\qquad
 \tau=\min_{i=1,2}\res{-ib}a=\res{-zb}a .
\]
If \(2\ell<a\), failure gives \(F=3\ell-a,\ (k,z)=(1,2)\).
If \(2\ell>a\), it gives \(F=3\ell-2a,\ (k,z)=(2,1)\).
Thus \(F=L-\tau,\ 3L-kF=a,\ 3\tau+zF=a\).
By \cite[Theorems 4.4 and 5.1]{Turns} one needs
\[
                       e\ge T=\min(D,C-F,\tau).
\]
The least admissible \(e\ge T\) is attained when \(e>T\)
or either of \(D,C-F\) attains the minimum.
If \(e=T=\tau<\min(D,C-F)\), apply \cite[Theorem 4.2]{Band}
with both multiplicities one. Its exact test uses forward
packets of \(k\) bands with budget \(D\) and backward packets
of \(z\) with budget \(C\). It decides whether this \(e\)
or \(e+a\) is optimal, with an indexed construction in either
case. All hypotheses have thus been checked also for the
exceptional two-band filling.

All tests above involve a bounded number of integers of
\(O(\mathcal L)\) bits. In particular the canonical height
uses \(\alpha=\res{Ha^{-1}}b\). The certificate can specify
the normalized walls and tile sides, the method, sign and
count. The verifier normalizes the original input again,
recomputes the branch and all integer tests, checks the width
needed for its construction, and compares the certified count
to the request. The earlier indexed constructions are used
only in their proved ranges. For the new words the run
lengths, number of letters of each kind, total cost, final
phases and frame bound follow by the arithmetic above.
Verification requires no traversal of a run. The prefix
rules and Lemma~\ref{frame} recover individual grids by a
bounded number of operations or by binary search on indices
of \(O(\mathcal L)\) bits. Some slots in the earlier
correction schedules are empty. Such a lookup returns an
empty marker and contributes zero tiles. This gives soundness and
completeness on the stated domains.
\end{proof}

\subsection{Scope}

The calculation in Theorem~\ref{six} is also formalized in
Lean 4, including reduction from real placements, the clipped
sum inequality, and the six-grid construction. The general
order tests and their bit bounds are written proofs.
Example~\ref{lost} explains a limitation of using only
the multiset of letters on a sample. With several special
samples, neighboring exceptional columns can change the
active counts before a sample is completed. The ordering
proof in Lemma~\ref{ordered} uses an ordinary predecessor.
It gives no such assertion in general. Neither these methods
nor choosing a recursive description of grids proves that
every feasible binary input admits a polynomial-bit witness.

\end{document}